\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{XCharter}
\usepackage[latin,english]{babel}
\else
\usepackage{fontspec}
\usepackage{polyglossia}\setmainlanguage{english}\setotherlanguages{latin}
\fi
\usepackage{microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{setspace}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage[most]{tcolorbox}
\usepackage{tikz}

\newtcolorbox{statement}[1][]{enhanced, breakable, colback=white, colframe=black!55, boxrule=0.6pt, arc=0pt,
  left=6pt, right=6pt, top=3pt, bottom=3pt, before skip=8pt, after skip=8pt,
  title={#1}, coltitle=black, colbacktitle=black!6, fonttitle=\small\bfseries}
\theoremstyle{plain}
\newtheorem{proposition}{Proposition}
\newtheorem{theorem}[proposition]{Theorem}
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\q}[1]{«\,#1\,»}
\newcommand{\la}[1]{\textlatin{\emph{#1}}}

\title{One minimum too many: Euler's paradox of 1779 in the calculus of variations\\ (E735, \emph{De insigni paradoxo})}
\author{Michel Hua\\[2pt]\small Independent researcher, Paris, France\thanks{ORCID 0009-0002-8304-0683. This text, the transcription it reads and the Lean proofs it cites were written by Claude (Anthropic) under the author's direction.}}
\date{24 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent In E735, presented in 1779 and printed in 1811, Euler looks for the curve between two points
that makes $\int\!\sqrt{x}\,ds$ least, where $x$ is the depth below a horizontal line. The calculus gives two parabolas, one, or none. Euler observes that a broken line, vertical, horizontal and vertical
again, can do better, and that it is itself a minimum which the calculus did not show.
Such solutions are usually named after Goldschmidt, who met one in 1831 for the surface of revolution of
least area. Euler also says that both parabolas are minima. Only the lower one is: the
upper is never a minimum, nor is the single parabola of the limiting case. Todhunter proved this in 1871,
apparently without knowing the memoir, and noted that Goldschmidt had made the same mistake with
his two catenaries. The two parabolas are, as Euler and Todhunter both say, the two shots that reach the same target; we show that the high one
fails because it touches the parabola of safety on the way. We give a short proof of the whole answer, starting from Euler's own formula.
\par\medskip\noindent\textit{2020 Mathematics Subject Classification.} 01A50; 49-03, 49K05.\par
\end{abstract}

\section{The memoir}\label{sec:memoir}

\la{De insigni paradoxo, quod in analysi maximorum et minimorum occurrit}~\cite{e735,archive} was presented to
the St.~Petersburg Academy on 31~May 1779 and printed in 1811, long after Euler's death. We cite the pages of
that printing, read on the scan of the Euler Archive. The author has compared the passages of pp.~21--25 used below with
that scan.

Below a horizontal line~$AB$ a curve is to be drawn between two given points, so that the sum of its elements,
each multiplied by the square root of its depth~$x$ below~$AB$, is least. Euler notes (§~3) that this is the
principle of least action for a projectile whose speed is that of a fall from~$AB$, so that the curve must be a
parabola. His rule for such problems gives (§~4)
\begin{equation}\label{eq:first}
\frac{p\sqrt{x}}{\sqrt{1 + pp}} = \sqrt{a}, \qquad p = \frac{dy}{dx},
\end{equation}
where $y$ is measured along~$AB$. The solutions are the parabolas with vertical axis, vertex at depth~$a$ and
parameter~$4a$ (§~5). The focus is at depth~$2a$, and $AB$ is the common directrix.

Let $F$ and~$H$ be the points, $f$ and~$h$ their depths, $2g$ their horizontal distance. In §~9 Euler
finds
\[ a = \frac{gg}{f + h \pm 2\sqrt{fh - gg}}, \]
printed with the upper sign only, though he calls the sign of the root ambiguous in §~11.
So there are two parabolas if $gg < fh$, one if $gg = fh$ and none if $gg > fh$. He calls the integral the
\emph{momentum} of the curve, and finds for the arc~$FH$ (§~12), again with the upper signs,
\begin{equation}\label{eq:euler}
\tfrac23\bigl(f + h \mp \sqrt{fh - gg}\bigr)\sqrt{f + h \pm 2\sqrt{fh - gg}}.
\end{equation}
Then comes the paradox (Figure~\ref{fig:p24}).

\begin{statement}[E735, §§ 11--15 (pp. 21--25), extracts]
\textbf{§ 11.} Whenever $fh > gg$, on account of the ambiguous radical sign, two parabolas passing
through $F$ and $H$ can be exhibited, \emph{to each of which the character of a minimum will belong}, although they
differ very much from one another.

\smallskip\noindent\textbf{§ 13.} Whenever therefore $gg < fh$, \emph{two minima can always be
exhibited} [\ldots]

\smallskip\noindent\textbf{§ 14.} Let us consider more closely the case $gg = fh$ [\ldots] the momentum of this
arc~$FH$ will be $\frac23(f + h)^{3/2}$. But if here we proceed to~$H$ by the path $FfhH$, the momentum
of this path will be $\frac23(f\sqrt f + h\sqrt h)$, which is manifestly always less than the one we found for
the parabolic arc~$FH$, \emph{although this is a minimum in its kind}.

\smallskip\noindent\textbf{§ 15.} To explain these paradoxes one must note that the momentum of the path $FfhH$
is also a minimum in its kind. [\ldots] It will therefore seem strange that this true minimum was not shown to us
by the calculation; but the reason is clear enough, namely that this path is not a continuous line.
\end{statement}

\noindent (Our translation and our emphasis.) Here $f$ and~$h$ also name the points of~$AB$ above $F$ and~$H$; the
path $FfhH$ goes up to~$AB$, along it at no cost, and down again. A \q{continuous line} is, in the language of
the time, one that follows a single law. Euler adds that the broken line does satisfy~\eqref{eq:first}, piece by
piece, with the constant~$0$. In §~7 he had already found it better than a parabola: for $a = 1$, from the vertex to
the depth $x = 100$, the parabola gives about $\frac23\cdot1015$ and the broken path
$\frac23\cdot1001$.

\begin{figure}[ht]
\centering
\includegraphics[width=0.42\textwidth]{fig-p24.png}
\caption{E735, p.~24: §~14 and most of §~15. Facsimile from the scan of the Euler
Archive~\cite{archive}.}\label{fig:p24}
\end{figure}

\section{The two shots}\label{sec:shots}

Euler returns to the projectile in §§ 13 and~14. A body leaves~$F$ with the speed of a fall from the height~$Ff$; only
the direction of the shot is free. By the conservation of energy its speed at depth~$x$ is that of a fall from~$AB$, so its
momentum is, up to a constant factor, the action $\int v\,ds$. If $gg < fh$, he says, it can be thrown in two ways so as
to strike~$H$; if $gg = fh$ the arc~$FH$ is the longest throw; if $gg > fh$ no shot reaches~$H$ (Figure~\ref{fig:three}).

Let $t$ be the slope of the shot at~$F$, counted upwards. At the horizontal distance~$y$ the body is at the depth
\begin{equation}\label{eq:shot}
x = f - ty + \frac{(1 + tt)\,yy}{4f}.
\end{equation}
For a given point $(x, y)$ this is a quadratic equation in~$t$, whose discriminant has the sign of $4fx - yy$. The points that
can be reached are therefore those with $yy \leq 4fx$, and the curve $yy = 4fx$ touches all the trajectories
(Figure~\ref{fig:family}). We call it the \emph{bounding parabola}, with Todhunter~\cite[Art.~165]{todhunter}, who describes the two shots in the same
way; it is Torricelli's parabola of safety. The
trajectory of slope $t > 0$ touches it at the distance $y = 2f/t$.

For the point~$H$, where $y = 2g$, the two slopes have the sum $2f/g$. The greater one exceeds~$f/g$ and the smaller one does not reach
it. So the high shot touches the bounding parabola at a point~$K$ \emph{before}~$H$, while the low shot meets it only
beyond~$H$, or never. Section~\ref{sec:proof} turns this difference between Euler's two parabolas into a proof. In the language of Jacobi, $K$ is the point conjugate to~$F$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.7]
\draw (-2.45,0) node[left] {$A$} -- (2.45,0) node[right] {$B$};
\draw[gray,dashed,line width=0.9pt,domain=-2.2804:2.2804,samples=100] plot (\x,{-\x*\x/4});
\draw[,domain=0:1.6703,samples=70] plot ({\x},{-(1-0.26795*\x+0.26795*\x*\x)});
\draw[,domain=0:1.6703,samples=70] plot ({-\x},{-(1-0.26795*\x+0.26795*\x*\x)});
\draw[,domain=0:2.1505,samples=70] plot ({\x},{-(1-0.57735*\x+0.33333*\x*\x)});
\draw[,domain=0:2.1505,samples=70] plot ({-\x},{-(1-0.57735*\x+0.33333*\x*\x)});
\draw[,domain=0:2.2649,samples=70] plot ({\x},{-(1-1.00000*\x+0.50000*\x*\x)});
\draw[,domain=0:2.2649,samples=70] plot ({-\x},{-(1-1.00000*\x+0.50000*\x*\x)});
\fill (2.0000,-1.0000) circle (0.55pt);
\fill (-2.0000,-1.0000) circle (0.55pt);
\draw[,domain=0:1.8907,samples=70] plot ({\x},{-(1-1.73205*\x+1.00000*\x*\x)});
\draw[,domain=0:1.8907,samples=70] plot ({-\x},{-(1-1.73205*\x+1.00000*\x*\x)});
\fill (1.1547,-0.3333) circle (0.55pt);
\fill (-1.1547,-0.3333) circle (0.55pt);
\draw[,domain=0:1.0748,samples=70] plot ({\x},{-(1-3.73205*\x+3.73205*\x*\x)});
\draw[,domain=0:1.0748,samples=70] plot ({-\x},{-(1-3.73205*\x+3.73205*\x*\x)});
\fill (0.5359,-0.0718) circle (0.55pt);
\fill (-0.5359,-0.0718) circle (0.55pt);
\draw (0,-1) -- (0,0) node[above] {$f$};
\fill (0,-1) circle (0.75pt) node[below=2pt] {$F$};
\end{tikzpicture}
\caption{Shots from~$F$ with one speed, at elevations of $15$, $30$, $45$, $60$, $75$ and $90$ degrees. Dashed: the bounding
parabola, which touches each of them; the dots mark the contacts for $45$, $60$ and $75$ degrees. All the
trajectories have $AB$ for directrix.}\label{fig:family}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.7,baseline=(current bounding box.south)]
\draw (-0.12,0) -- (2.5,0);
\draw[gray,dashed,domain=0:2.1448,samples=60] plot (\x,{-\x*\x/4});
\draw[line width=1.1pt,domain=0:1.2000,samples=70] plot ({\x},{-(1-0.33333*\x+0.27778*\x*\x)});
\draw[,domain=0:1.2000,samples=70] plot ({\x},{-(1-3.00000*\x+2.50000*\x*\x)});
\fill (1.2,-1) circle (0.9pt) node[below] {$H$}; \fill (0.66667,-0.11111) circle (0.9pt); \node at (0.62,-0.33) {$K$};
\fill (0,-1) circle (0.9pt) node[below] {$F$};
\node at (1.2,-1.55) {$gg<fh$: two shots};
\end{tikzpicture}\hfill
\begin{tikzpicture}[scale=1.7,baseline=(current bounding box.south)]
\draw (-0.12,0) -- (2.5,0);
\draw[gray,dashed,domain=0:2.1448,samples=60] plot (\x,{-\x*\x/4});
\draw[line width=1.1pt,domain=0:2.0000,samples=70] plot ({\x},{-(1-1.00000*\x+0.50000*\x*\x)});
\fill (2,-1) circle (0.9pt) node[below] {$H$};
\fill (0,-1) circle (0.9pt) node[below] {$F$};
\node at (1.2,-1.55) {$gg=fh$: one shot};
\end{tikzpicture}\hfill
\begin{tikzpicture}[scale=1.7,baseline=(current bounding box.south)]
\draw (-0.12,0) -- (2.5,0);
\draw[gray,dashed,domain=0:2.1448,samples=60] plot (\x,{-\x*\x/4});
\draw[gray,domain=0:1.6000,samples=70] plot ({\x},{-(1-0.50000*\x+0.31250*\x*\x)});
\draw[gray,domain=0:2.0000,samples=70] plot ({\x},{-(1-1.00000*\x+0.50000*\x*\x)});
\draw[gray,domain=0:1.6000,samples=70] plot ({\x},{-(1-2.00000*\x+1.25000*\x*\x)});
\draw[densely dotted,line width=1.1pt] (0,-1) -- (0,-0.012) -- (2.4,-0.012) -- (2.4,-1);
\fill (2.4,-1) circle (0.9pt) node[below] {$H$};
\fill (0,-1) circle (0.9pt) node[below] {$F$};
\node at (1.2,-1.55) {$gg>fh$: none};
\end{tikzpicture}
\caption{Euler's three cases, for $f = h = 1$ and $2g = 1.2$, $2$, $2.4$. Left: the low shot (thick) is a local minimum;
the high shot (thin) touches the bounding parabola at~$K$, before~$H$, and is not. Middle: the longest throw touches it
at~$H$. Right: every shot falls short, and only the broken line (dotted) is left.}\label{fig:three}
\end{figure}

\section{What is true}\label{sec:true}

Euler distinguishes a minimum \q{in its kind}, compared with neighbouring curves, from the least value of all. We
call these a \emph{local} and an \emph{absolute} minimum. Neighbouring means close to the curve at every point.
Curves have finite length and do not go above~$AB$. We suppose $f, h, g > 0$, and write $B$ for the momentum
$\frac23(f^{3/2} + h^{3/2})$ of the broken line.

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item The broken line $FfhH$ is always a local minimum.
\item If $gg < fh$, the parabola with the lower vertex is a local minimum. The one with the higher vertex is not, and
its momentum is greater than~$B$.
\item If $gg = fh$, the single parabola is not a local minimum.
\item The absolute minimum is $B$ if $gg \geq fh$, and the lesser of $B$ and the momentum of the lower
parabola if $gg < fh$.
\end{enumerate}
\end{theorem}

So the first of Euler's two minima \q{in their kind} in §§~14--15, the parabola of the limiting case, is not one;
the second, the broken line, is. Of the two minima of §§ 11 and~13 one must go (Figure~\ref{fig:draw}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=3.4]
\draw (-0.15,0) -- (2.15,0) node[right] {$AB$};
\draw[gray,dashed,domain=0:2.09,samples=60] plot (\x,{-\x*\x/4});
\node[gray,right] at (2.09,-1.09) {$y^2 = 4fx$};
\draw[densely dotted,line width=1.1pt] (0,-1) -- (0,-0.008) -- (1.6,-0.008) -- (1.6,-1);
\draw[domain=0:1.6,samples=80] plot (\x,{-(0.2+(\x-0.8)*(\x-0.8)/0.8)});
\draw[line width=1.1pt,domain=0:1.6,samples=60] plot (\x,{-(0.8+(\x-0.8)*(\x-0.8)/3.2)});
\draw[gray,thin] (0,-1) -- (1.6,-1);
\fill (0,-1) circle (0.4pt) node[left] {$F$};
\fill (1.6,-1) circle (0.4pt) node[below right] {$H$};
\node[above] at (0,0) {$f$}; \node[above] at (1.6,0) {$h$};
\fill (1,-0.25) circle (0.4pt) node[above right=-1pt] {$K$};
\fill (0.8,-0.4) circle (0.4pt) node[right] {$S_+$};
\fill (0.8,-1.6) circle (0.4pt) node[right] {$S_-$};
\end{tikzpicture}
\caption{The case $f = h = 1$, $2g = 1.6$. Thick: the lower parabola, focus~$S_-$, a local minimum. Thin: the upper
parabola, focus~$S_+$, not a minimum. Dotted: the broken line $FfhH$, a local minimum, and here the absolute
one. Dashed: the bounding parabola, touched by the upper parabola at~$K$.}\label{fig:draw}
\end{figure}

\section{Proof}\label{sec:proof}

Put $s = f + h$ and let $c$ be the length of the chord~$FH$, so that $c^2 = 4g^2 + (h - f)^2$.

\begin{lemma}\label{lem:form}
Suppose $gg \leq fh$. The momenta~\eqref{eq:euler} are
\[ M_\pm = \frac{1}{3\sqrt2}\Bigl((s + c)^{3/2} \pm (s - c)^{3/2}\Bigr). \]
The sign~$+$ belongs to the parabola with its focus above the line~$FH$, the sign~$-$ to the one with its focus
below; for $gg = fh$ the focus is on the segment~$FH$.
\end{lemma}

\begin{proof}
Let $u = \sqrt{s + c}$ and $w = \sqrt{s - c}$. Then $u^2 + w^2 = 2s$, and
$uw = \sqrt{s^2 - c^2} = 2\sqrt{fh - gg}$. So $f + h \pm 2\sqrt{fh - gg} = \frac12(u \pm w)^2$ and
$f + h \mp \sqrt{fh - gg} = \frac12(u^2 + w^2 \mp uw)$, and~\eqref{eq:euler} becomes
$\frac{1}{3\sqrt2}(u \pm w)(u^2 \mp uw + w^2) = \frac{1}{3\sqrt2}(u^3 \pm w^3)$.

Since $AB$ is the directrix, the focus is at the distances $f$ from~$F$ and $h$ from~$H$. The two foci are
the intersections of two circles, symmetric about the line~$FH$; they coincide, on the segment~$FH$, when
$c = s$, that is $gg = fh$. The depth of the focus is~$2a$, which is smaller for the sign~$+$.
\end{proof}

Fix~$F$. Let $D$ be the set of points at depth $x$ and horizontal distance~$y$ from~$F$ with $y^2 < 4fx$; for~$H$
this is $gg < fh$. The boundary of~$D$ is the bounding parabola of Section~\ref{sec:shots}, with its vertex at the point~$f$ of~$AB$.
For $P$ in~$D$ or on its boundary let $S(P)$ be the value~$M_-$ for the points $F$ and~$P$, with $S(F) = 0$. It is
continuous, and on the boundary, where $c = s$, it is $\frac23(f + x)^{3/2}$.

\begin{lemma}\label{lem:eik}
At every point of~$D$ other than~$F$ the gradient of~$S$ has length~$\sqrt{x}$.
\end{lemma}

\begin{proof}
Let $e$ be the unit vector pointing down and $n$ the one from~$F$ to~$P$; these are the gradients of $x$ and of~$c$.
With $u$, $w$ as above,
\[ \nabla S = \frac{1}{2\sqrt2}\bigl(u(e + n) - w(e - n)\bigr) = \frac{1}{2\sqrt2}\bigl((u - w)\,e + (u + w)\,n\bigr). \]
Since $c\,(e\cdot n) = x - f$, the square of its length is
$\frac18\bigl(2(u^2 + w^2) + 2(u^2 - w^2)\,e\cdot n\bigr) = \frac18\bigl(4s + 4(x - f)\bigr) = x$.
\end{proof}

\begin{proposition}\label{prop:key}
Let $L$ be a curve from~$F$ to~$H$. If $L$ stays in~$D$, its momentum is at least~$M_-$. If it does not, its
momentum is at least~$B$, with equality only if $L$ goes from~$F$ straight up to~$AB$, moves along~$AB$, and goes
straight down to~$H$.
\end{proposition}

\begin{proof}
If $L$ stays in~$D$, then by Lemma~\ref{lem:eik} $\int_L\!\sqrt{x}\,ds \geq \int_L \nabla S\cdot dr = S(H) = M_-$, where we follow $L$
from its last passage through~$F$; $S$ is continuous there.

Otherwise let $P$, at depth~$k$, be the first point of~$L$ on the boundary of~$D$. By the same argument the momentum
from~$F$ to~$P$ is at least
$S(P) = \frac23(f + k)^{3/2} \geq \frac23(f^{3/2} + k^{3/2})$. From $P$ to~$H$, since $ds \geq |dx|$, it is
at least $\frac23(h^{3/2} - k^{3/2})$. The sum is at least~$B$. Equality requires $k = 0$, so $P$ is the
point~$f$; it then requires that the first part have momentum $\frac23f^{3/2}$ and the second
$\frac23h^{3/2}$, that is, that $L$ move only vertically and never turn back below~$AB$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(1) A point of~$AB$ strictly between $f$ and~$h$ is outside $D$ and not on its boundary. So a curve
close enough to $FfhH$ leaves~$D$, and its momentum is at least~$B$.

(2) Let $gg < fh$. The arc of the lower parabola has its focus below the chord, so it subtends at the focus an angle less than two
right angles. For a point~$P$ of the arc, between $F$ and~$H$, the arc~$FP$ subtends less still, so the
focus is not on the segment~$FP$, and $P$ is not on the boundary of~$D$. The arc is therefore in~$D$, and so are the
neighbouring curves from~$F$ to~$H$, whose momentum is at least~$M_-$.

The arc of the upper parabola subtends more than two right angles, so it contains a point~$K$, before~$H$, such that
the focus is on the segment~$FK$; it is the point~$K$ of Section~\ref{sec:shots}. For $P$ on the arc a little beyond~$K$, the focus is just above the
chord~$FP$. Replace the arc~$FP$ by that of the other parabola through $F$ and~$P$. The momentum
decreases, because $M_- < M_+$ for these points. As $P$ approaches~$K$ the two foci, symmetric about the
line~$FP$, come together, and so do the two arcs. So there are curves as close as we please to the upper
parabola with a smaller momentum.

For given $f$ and~$h$ the function~$M_+$ increases with~$c$, since its derivative is $(u - w)/(2\sqrt2) > 0$. For
$g = 0$ we have $c = |h - f|$ and $M_+ = B$. So $M_+ > B$ for $g > 0$.

(3) Let $gg = fh$. The arc touches the bounding parabola at~$H$. For a point~$P$ of the bounding parabola near~$H$ and
less deep, at depth $k < h$, take the single parabolic arc from~$F$ to~$P$, of momentum $\frac23(f + k)^{3/2}$, and then the bounding
parabola from~$P$ to~$H$. There $y^2 = 4fx$ gives $\sqrt{x}\,ds = \sqrt{x + f}\,dx$, so this second part has momentum
$\frac23(f + h)^{3/2} - \frac23(f + k)^{3/2}$, and the total is exactly that of the arc~$FH$. But the
bounding parabola does not satisfy~\eqref{eq:first}: its $p$ is $\sqrt{f/x}$, and the left side is
$\sqrt{fx/(x + f)}$, not a constant. So the part~$PH$ can be changed, as little as we please, into a
curve of smaller momentum. As $P$ tends to~$H$, all these curves tend to the arc~$FH$.

(4) This is Proposition~\ref{prop:key}, the values $M_-$ and~$B$ being attained.
\end{proof}

For given $f$ and~$h$ the momentum~$M_-$ increases with~$g$, from $\frac23|h^{3/2} - f^{3/2}|$ to
$\frac23(f + h)^{3/2}$, and so passes~$B$ exactly once, before the parabolas disappear.
Table~\ref{tab:num} gives some values for $f = h = 1$. The broken line becomes the best path from $2g = \sqrt{8\sqrt3 - 12} = 1.3625$ on (rounded), while the parabolas exist up to $2g = 2$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllll@{}}
\toprule
distance $2g$ & lower parabola $M_-$ & upper parabola $M_+$ & broken line $B$ & least \\
\midrule
$0.5$ & $0.4987$ & $1.3647$ & $1.3333$ & lower parabola \\
$1$ & $0.9890$ & $1.4604$ & $1.3333$ & lower parabola \\
$1.3625$ & $1.3333$ & $1.5733$ & $1.3333$ & equal \\
$1.6$ & $1.5503$ & $1.6696$ & $1.3333$ & broken line \\
$2$ & $1.8856$ & $1.8856$ & $1.3333$ & broken line \\
\bottomrule
\end{tabular}
\caption{Momenta for $f = h = 1$, rounded to four decimals.}\label{tab:num}
\end{table}

\begin{remark}
Theorem~\ref{thm:main} is checked in Lean~4 with Mathlib, in the file
\href{https://github.com/Commutator-IO/EulerArchivesProofs/blob/1d85157/Euler/Analysis/E735.lean}{\texttt{Euler/Analysis/E735.lean}}
(commit \texttt{1d85157}), without \texttt{sorry} or added axioms. A version of it is also in the public collection Lean Pool, as the project
\href{https://github.com/LeanPool/lean-pool/tree/01ea6940de16fae98da6ea305a44ed7431cd08fe/LeanPool/LeastActionProjectile}{\texttt{LeastActionProjectile}}
(merged on 23~December 2026). In \texttt{E735.lean} the parabolas and the broken line are given as curves and
their momenta computed, and they agree with Euler's. A curve is a pair of continuous functions on~$[0,1]$ with a derivative on the
right, so that corners are allowed, and with integrable momentum. For points~(2) and~(3) the file uses explicit
curves made of two parabolas; in~(3) the second one takes the place of the changed part~$PH$. The case of equality in
Proposition~\ref{prop:key} and Table~\ref{tab:num} are not in the file.
\end{remark}

\section{Goldschmidt and Todhunter}\label{sec:later}

The surface of revolution of least area leads to $\int\!x\,ds$ in place of $\int\!\sqrt{x}\,ds$. Two points are joined by
two catenaries, one or none, and there is again a broken path, down to the axis, along it and up. That path is
commonly called Goldschmidt's discontinuous solution, after his prize essay of 1831~\cite{goldschmidt}, which we
know only through Todhunter. According to Todhunter~\cite[Art.~64]{todhunter}, Goldschmidt mentions it only briefly and does not show that it is a minimum. Euler had
described the same phenomenon for his integral in a memoir presented 52~years earlier and printed 20~years earlier, and had
said that the broken line is a minimum. His reason (§~15) is that the momentum grows when the points $f$ and~$h$ are
moved along~$AB$, which tests only some of the neighbouring curves. The problems are different, and we do not claim that
Goldschmidt knew the memoir.

In 1871 Todhunter treated exactly Euler's problem as one of least
action~\cite[Arts.~164--177, pp.~148--159]{todhunter}; he refers to an earlier discussion in the
\emph{Quarterly Journal of Mathematics} for November 1868, not consulted. He proves
that a parabolic arc is a minimum if and only if it subtends less than two right angles at the focus, that the
broken path is always a minimum, and that one of the two is the least. He has the closed form of
Lemma~\ref{lem:form}, which he takes from Lambert's theorem on the time in a parabolic arc, and the
replacement argument used above for the upper parabola. The mathematical content of
Theorem~\ref{thm:main} is thus his; the proof through Lemma~\ref{lem:eik}, which needs neither the second variation nor
Jacobi's theory, is offered for its brevity. For two points at equal depth~$a$ he finds the
change at the distance $a \times 1.36$ nearly, as in our table. The slopes of Section~\ref{sec:shots}, which locate the contact~$K$
before or after~$H$, are not in his chapter.

On the catenaries he writes (Art.~59, p.~55):
\begin{quote}
Goldschmidt erroneously thought that both catenaries corresponded to a minimum: see his page~27.
\end{quote}
This is the same slip as in E735. We found no mention of Euler in a machine-read text of the book, nor of the
memoir in that of Todhunter's \emph{History}~\cite{history}, on the nineteenth century; the
searches are not proof against misreadings.

Euler's own argument for the two minima is an analogy. A curve, he says in closing (§~15), can have several least
ordinates, very different from one another, provided each is less than its neighbours; so the momenta of both parabolas
\q{can be} minima. But two least ordinates of a curve have a greatest one between them. Here the two
true minima are the lower parabola and the broken line, and the upper parabola, whose momentum exceeds both, plays the part of the ordinate between. The test that tells which
extremal is a minimum was not yet available: Legendre's work on the second variation is of 1786, and Jacobi's of 1837.

\section{Modern accounts}\label{sec:modern}

The link between the memoir and Goldschmidt is not new. Hildebrandt made it in a lecture of 1983~\cite[p.~28]{hilde84}: Euler
found that an extremal can be a relative minimum while a polygonal line gives the absolute one, and
Goldschmidt studied the phenomenon later. Hildebrandt reports Carathéodory's remark that Euler believed every extremal to be either a
maximum or a minimum, and finds it strange that Euler did not think of a relative minimum or of a saddle point (pp.~28--29).
He does not discuss the two parabolas. They illustrate his remark, and also limit it: the minimum \q{in its kind} of
§§~14--15 is a relative minimum, so that the first of the two ideas is in the memoir; the upper parabola is the
case of the second, and there Euler did go wrong.

Giaquinta and Hildebrandt cite the memoir for the discovery that a variational integral can be minimized by a curve with
corners and by no smooth one~\cite[p.~38]{gh}. Their example of \q{Euler's paradox} (p.~39) is another integral,
$\int_0^1 (u'^2 - 1)^2\,dx$, and they do not mention the parabolas there. Euler's integral itself returns as an example of a later chapter (sect.~2.4, p.~295), under the name of Galileo's
law. We know those pages only through search extracts; in a search of the whole book the number E735 is found on p.~38 alone. Aycock's German translation~\cite{aycock} has no note on the two minima. His survey of Euler's
work~\cite{horizonte} mentions the memoir in a footnote, for the solution that satisfies the equation only in pieces.
The article of Lomelí and Rumbos~\cite{lomeli}, in spite of its title, discusses another integral. We have found no text that points out the
wrong claim on the two parabolas, but that chapter of Giaquinta and Hildebrandt, the edition of the memoir in the
\emph{Opera Omnia}, Goldstine's history~\cite{goldstine} and Hildebrandt's article of 1989~\cite{hildebrandt} remain to be read, and we
claim no priority.

\end{document}